\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{HTML}{153252}
\definecolor{accent}{HTML}{006F66}
\usepackage[colorlinks=true,citecolor=accent,linkcolor=accent,urlcolor=ink,
  pdftitle={Spherical Codes with 2d+k Points},pdfauthor={Jialin He}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\title{Spherical Codes with $2d+k$ Points}
\author{Jialin He\thanks{School of Mathematical Sciences, Key Laboratory of MEA,
and Shanghai Key Laboratory of PMMP, East China Normal University,
Shanghai 200241, China. Emails: \texttt{jlhe@math.ecnu.edu.cn}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For all sufficiently large $d$, we determine the optimal spherical code
with $2d+1$ points in $\R^d$ and prove its uniqueness up to isometry.
As conjectured by Ballinger et al., it consists of a pole and two regular
simplices in parallel hyperplanes. Let $\rho(d,n)$ be the least possible
maximum inner product between distinct points of an $n$-point code
on $S^{d-1}$. For every fixed
positive integer $k$, we prove
$\liminf_{d\to\infty}d\rho(d,2d+k)\ge\sqrt{\lceil k/2\rceil}$
without assuming antipodal symmetry. Equality holds precisely for $k=1,2$.
Together with a construction of Bukh and Cox, our lower bound gives
$d\rho(d,2d+k)\sim\sqrt{k/2}$ as $k\to\infty$ with $d$ sufficiently
large in terms of $k$. This disproves Balla's conjecture that the order
of growth in this range is $k^{1/3}$.
\end{abstract}

\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}

\section{Introduction}
An optimal spherical code of $n$ points on the unit sphere $S^{d-1}$
maximizes the minimum angle between distinct points, or equivalently attains
\[
 \rho(d,n)=\min_{x_1,\ldots,x_n\in S^{d-1}}
                    \max_{1\le i<j\le n}\langle x_i,x_j\rangle .
\]
For $d\ge2$, the $2d$ signed coordinate vectors attain $\rho(d,2d)=0$.
By Rankin's orthoplex bound~\cite[Theorem~1(iv)]{rankin},
$\rho(d,2d+k)>0$ for every $k\ge1$. How large is $\rho(d,2d+k)$ beyond this threshold?

Ballinger et al.~\cite[Conjecture~3.1]{ball}
conjectured that for each $d\ge2$ the configuration described below,
with a pole and two regular simplices in dual position, is the unique
optimal code of $2d+1$ points up to isometry. We prove this for all
sufficiently large $d$. By pairing nearly antipodal points and projecting their differences,
we obtain a rank bound for arbitrary codes. For fixed $k$, the bound is asymptotically
sharp exactly when $k=1,2$. Together with a construction of Bukh and
Cox, it answers a question of Balla by giving the leading term
$\sqrt{k/2}$ for $d\rho(d,2d+k)$ as $k\to\infty$ with $d$ sufficiently
large in terms of $k$.

As noted in~\cite[p.~1]{cdl}, Ericson and Zinoviev~\cite[Section~5.10,
pp.~169--174]{ez} describe this code in Example~5.10.4. For $d\ge3$, let $y\in S^{d-1}$ be the pole. The two
simplices lie at heights $s$ and $-t$ along $y$, where $s$ is the
unique solution in $(0,1/d)$ of
\begin{equation}\label{target}
 (d-1)s(1+t)=\sqrt{(1-s^2)(1-t^2)},\qquad t=\sqrt{s+(1-s)/d}.
\end{equation}
The left side increases from zero to a value above one, since
$(d-1)t>1$ at $s=1/d$, and the right side decreases. If
$v_1,\ldots,v_d$ form a regular simplex on the unit sphere in $y^\perp$,
the two simplices have vertices
\[
 a_i^*=sy+\sqrt{1-s^2}\,v_i,\qquad
 b_i^*=-ty-\sqrt{1-t^2}\,v_i\qquad(1\le i\le d).
\]
Since $\langle v_i,v_j\rangle=-1/(d-1)$ for $i\ne j$, \eqref{target} gives
$\langle y,a_i^*\rangle=\langle b_i^*,b_j^*\rangle
=\langle a_i^*,b_j^*\rangle=s$. All other inner products between
distinct points are negative.

\begin{theorem}\label{main}
For all sufficiently large $d$, the value of $\rho(d,2d+1)$ is the
number $s$ in \eqref{target}. Every optimal code is an orthogonal
image of the configuration above.
\end{theorem}

Our proof gives no explicit threshold for $d$.
Ballinger et al.~\cite[Section~3.3]{ball} obtained the cubic
$d(d-2)^2s^3-d^2s^2-ds+1=0$ and the expansion of $s$ below.
From \eqref{target} we recover this expansion and find the inner product
within each pair.
\begin{equation}\label{expansion}
 \langle a_i^*,b_i^*\rangle=s-\Delta,\qquad \Delta=ds(1+t)=1+O(d^{-1}),\qquad
 s=d^{-1}-\sqrt2\,d^{-3/2}+O(d^{-2}).
\end{equation}
Indeed, \eqref{target} gives
$\langle a_i^*,b_i^*\rangle=-st-(d-1)s(1+t)=s-\Delta$.
Since $s<1/d$ and $t=O(d^{-1/2})$, the right side of \eqref{target}
is $1+O(d^{-1})$, and so is $\Delta$. Consequently
$ds=1+O(d^{-1/2})$ and $t=\sqrt{2/d}+O(d^{-1})$.
Substitution into $s=\Delta/(d(1+t))$ gives~\eqref{expansion}.

The rank bound that gives the leading term $1/d$ applies to every fixed
$k$. An analysis of near equality determines when it is asymptotically sharp.

\begin{theorem}\label{excess}
For every fixed positive integer $k$,
\[
 \liminf_{d\to\infty}d\rho(d,2d+k)\ge\sqrt{\lceil k/2\rceil}.
\]
For $k=1,2$ the limit exists and equals one. For every $k\ge3$
the inequality is strict.
\end{theorem}

For comparison, consider an antipodal code consisting of $d+h$ pairs
$\{\pm x_i\}$. The Welch bound~\cite{welch} gives
$\max_{i\ne j}|\langle x_i,x_j\rangle|\ge\sqrt{h/(d(d+h-1))}$.
For fixed $h\ge2$, Bukh and Cox~\cite[Theorem~2(a)]{bc} improved
the leading constant $\sqrt h$ for such codes. Without any symmetry
assumption, Theorem~\ref{excess} gives
$\liminf_{d\to\infty}d\rho(d,n)>\sqrt h$ for both $n=2d+2h$ and
$n=2d+2h-1$. For $k\ge3$, our proof gives neither an explicit gap
nor the existence of a limit.

For $k=3$, strictness gives an $\epsilon>0$ such that, for all large $d$
and $1/d\le\alpha\le(\sqrt2+\epsilon)/d$, the maximum size of a code
with pairwise inner products at most $\alpha$ is $2d+2$. A regular
$d$-simplex and its negative attain this size, although for $d>2$
this code does not locally minimize the maximum inner product~\cite[Appendix~A]{ball}.

Balla~\cite[Theorem~1]{balla} proved that for all $d\ge2$ and $k\ge1$,
\[
 (2d+k)\rho(d,2d+k)\ge (1+8k/27)^{1/3}-1 .
\]
For $k$ proportional to $d$, this bound is sharp up to a constant factor
in infinitely many dimensions~\cite[Remark~4]{balla}. Balla~\cite[Section~3]{balla}
conjectured that $d\rho(d,2d+k)$ has order $k^{1/3}$ as $k\to\infty$
with $d$ sufficiently large in terms of $k$. Theorem~\ref{excess} disproves
this conjecture and, together with the construction of Bukh and
Cox~\cite[Theorem~6]{bc}, gives the asymptotic formula $d\rho(d,2d+k)\sim\sqrt{k/2}$.

\begin{theorem}\label{asymptotic}
For every $\eta>0$ there exists $k_0$ such that for every integer
$k\ge k_0$ there exists $d_0=d_0(k,\eta)$ for which all $d\ge d_0$ satisfy
\[
     (1-\eta)\sqrt{k/2}\le d\rho(d,2d+k)\le(1+\eta)\sqrt{k/2}.
\]
\end{theorem}

Section~\ref{ranksection} proves the lower bound in Theorem~\ref{excess}
and deduces Theorem~\ref{asymptotic}. In Section~\ref{exactsection}
we use the second term in \eqref{expansion} to identify the pole and
prove Theorem~\ref{main}. Section~\ref{strictsection} rules out equality
in Theorem~\ref{excess} for $k\ge3$.

\section{Pairing and rank estimates}\label{ranksection}
For fixed $d\ge3$, B\"or\"oczky et al.~\cite[Theorem~1.1]{stability}
proved that a code of at least $2d$ points with sufficiently small
maximum inner product has exactly $2d$ points and is close to a regular
cross polytope. At the scale $O(1/d)$ extra points are possible. We pair
all but a bounded number of points, then use the linear dependences
among the projected differences to bound $k$.

Throughout this section $s$ denotes an upper bound on the pairwise
inner products of $n=2d+k$ unit vectors with Gram matrix $G$.
Let $J$ denote an all-ones matrix of the required size and let
$\|\cdot\|_F$ and $\|\cdot\|_{\op}$ denote the Frobenius and operator
norms. In the next lemma $M=ns$ and the implicit constant is absolute.

\begin{lemma}\label{match}
If $0\le s\le1/10$ and $k\ge0$, then
\[
       \sum_{i=1}^n\varepsilon_i=O((1+M)^4),\qquad
       \varepsilon_i=1+\min_{j\ne i}G_{ij}.
\]
For any $0<\delta\le1/20$, the indices with $\varepsilon_i\le\delta$
are partitioned into pairs with inner product at most $-1+\delta$.
\end{lemma}
\begin{proof}
Let $A=I+sJ-G$. Its entries are nonnegative. We bound $\|A^2-I\|_F$
to show that, for bounded $M$, most rows of $A$ have one entry close to one.

The matrix $G$ is positive semidefinite of rank at most $d$, and
$sJ$ has rank at most one. Thus $G-sJ$ has at most $d$ positive
eigenvalues and at most one negative eigenvalue. Denote the positive
ones by $t_1,\ldots,t_d$, padding with zeros, and the negative one
by $-a$, with $a=0$ if there is none. Then $0\le a\le M$ and
$\sum_i t_i=n-M+a$. Expanding $\tr A^3\ge0$ gives
\[
 \sum_i(t_i-2)^2(t_i+1)
 =\sum_i(t_i^3-3t_i^2)+4d\le a^3+3a^2+3M-2k .
\]
Each summand is nonnegative, so $\max_i t_i=O(1+M)$. Hence
\[
 \|A^2-I\|_F^2=\sum_i t_i^2(t_i-2)^2+a^2(a+2)^2=O((1+M)^4).
\]
Also, $\sum_i t_i^2\ge4\sum_i t_i-4d$ implies
$\tr A^2\ge n+2k-2M+4a+a^2$.

To see how the squared norm $h_i=(A^2)_{ii}$ of row $i$ is
concentrated in its largest entry, let $r_i=\max_j A_{ij}^2$.
Since $A$ is entrywise nonnegative,
\[
 \sum_i h_i(h_i-r_i)
 \le \sum_i\sum_{j\ne l}A_{ij}^2 A_{il}^2
 \le \sum_{j\ne l}(A^2)_{jl}^2 .
\]
If $h_i\ge1/2$, then $h_i-r_i\le2h_i(h_i-r_i)$. Otherwise
$h_i-r_i\le2(1-h_i)^2$. Thus $\sum_i(h_i-r_i)\le2\|A^2-I\|_F^2$.
Since $\sum_i h_i=\tr A^2\ge n-2M$, it follows that
$\sum_i((1+s)^2-r_i)=O((1+M)^4)$. If the maximum defining $r_i$
is attained off the diagonal, then
$(1+s)^2-r_i=\varepsilon_i(2+2s-\varepsilon_i)\ge\varepsilon_i$.
Otherwise $(1+s)^2-r_i=1+2s\ge\varepsilon_i$.
Finally, two points with inner products at most $-1+\delta$ with
a third point would have mutual inner product at least
$2(1-\delta)^2-1>s$. Hence each index with $\varepsilon_i\le\delta$
has exactly one partner.
\end{proof}

We now fix $k\ge1$ and consider a sequence of codes with $d\to\infty$
and $ns$ bounded. Lemma~\ref{match} with $\delta=1/20$ leaves $O(1)$
unpaired points. For each pair write
\[
 x_i^\pm=u_i\pm w_i,\qquad
 \langle u_i,w_i\rangle=0,\qquad \|u_i\|^2+\|w_i\|^2=1 .
\]
For either endpoint the quantity in Lemma~\ref{match} is
$1+\langle x_i^+,x_i^-\rangle=2\|u_i\|^2$. Thus
$\sum_i\|u_i\|^2\le T$ for a fixed $T$. Averaging over the four choices of signs gives
$\langle u_i,u_j\rangle\le s$ for $i\ne j$. Also,
$|\langle w_i,y\rangle|\le s-\langle u_i,y\rangle$ for any point $y$
outside the pair.

We order the pairs by decreasing $\|u_i\|$. For a fixed positive integer $p$,
the first $p$ pairs and the unpaired points form the exceptional set. Every remaining pair
satisfies $\|u_i\|^2\le T/(p+1)$. By compactness and a diagonal
argument we pass to a subsequence with a fixed number of unpaired points
on which the exceptional Gram matrix converges for each fixed $p$.

Let $b$ be the size of the exceptional set and $\ell$ the rank of its limiting
Gram matrix. We choose $\ell$ exceptional points whose limiting
Gram matrix is positive definite and let $P$ project orthogonally
onto their span. We relabel the remaining $m=(n-b)/2$
pairs by $1,\ldots,m$ and let $U_0,W_0$ have columns $u_i,w_i$,
respectively. In orthonormal coordinates on the
orthogonal complement of this span, write
\[
 U=(I-P)U_0,\qquad W=(I-P)W_0,\qquad D=I-W^\top W,\qquad A=U^\top W .
\]
To bound $s$ from below, we compare the dimension bound
$\dim\ker W\ge m-d+\ell$ with an upper bound in terms of $ms$.
Section~\ref{strictsection} also uses the estimates for $A$.

\begin{lemma}\label{loss}
For each $\eta>0$ and every sufficiently large fixed $p$, the following
bounds hold for all sufficiently large $d$ along the subsequence.
\begin{equation}\label{rank}
 \ell\ge\lceil b/2\rceil,\qquad
 (k-b)/2+\ell=m-d+\ell\le\dim\ker W\le(ms+\eta)^2 .
\end{equation}
Moreover, one can choose a matrix $V$ with columns $v_i$ in the unit
ball of $\R^{d-\ell}$ and an entrywise nonnegative symmetric matrix
$R$ such that $\|U-\sqrt s\,V\|_{\op}\le\eta$ and $\|R\|_F\le\eta$.
For $h_{ij}=1-v_i^\top v_j$, the following inequalities hold for
all $i,j$ and both signs $\sigma\in\{-1,1\}$.
\begin{equation}\label{fourmore}
 \max\{|D_{ij}|,|A_{ij}|\}\le sh_{ij}+R_{ij},\qquad
 |A_{ij}-\sigma A_{ji}|\le sh_{ij}-\sigma D_{ij}+R_{ij}.
\end{equation}
\end{lemma}

\begin{proof}
Let $G_0$ be the limiting Gram matrix of the exceptional set.
As $s\to0$, its off-diagonal entries are nonpositive. By
Perron--Frobenius, $I-G_0$ has spectral radius equal to its largest
eigenvalue, at most one. Hence $G_0$ has spectrum in $[0,2]$ and
$b=\tr G_0\le2\ell$. Also, $W$ has only $d-\ell$ rows.

We first control the change in inner products under projection.
Let $Y$ have the $\ell$ chosen columns and let $B_0=\lim Y^\top Y$.
Since $B_0$ is positive definite, the same argument gives
$\|I-B_0\|_{\op}<1$. Thus $B_0^{-1}=\sum_{j\ge0}(I-B_0)^j$
is entrywise nonnegative. For the matrix $Z$ of the $2m$ remaining
endpoints, $K=Z^\top Y\le sJ$ entrywise. Moreover, $\|K\|_F=O_p(1)$
by $|W_0^\top Y|\le sJ-U_0^\top Y$ and $\|U_0\|_F^2\le T$,
where the constant may depend on $p$.
Since $\|sJ\|_F=s\sqrt{2m\ell}=o(1)$ for fixed $p$ and
$(Y^\top Y)^{-1}\to B_0^{-1}$,
\[
 Z^\top PZ=K(Y^\top Y)^{-1}K^\top
     =(sJ-K)B_0^{-1}(sJ-K)^\top+o_F(1),
\]
where $o_F(1)$ denotes a matrix tending to zero in Frobenius norm.
The main term is entrywise nonnegative. Thus subtracting $Z^\top PZ$
from $Z^\top Z$ increases no entry by more than the corresponding
absolute error.

The endpoint inequalities involve $s-(U^\top U)_{ij}$.
To obtain nonnegative weights, we approximate $U$ by $\sqrt s\,V$
with $\|v_i\|\le1$. Let $P_L$ project onto the first $L$ left singular
directions of $U$ in the range of $I-P$. Then $P_LU=P_LU_0$ and
$\|(I-P_L)U\|_{\op}\le\sqrt{T/L}$ since
the sum of the squared singular values is at most $T$. For fixed $\delta>0$, we claim that
\[
 \sum_{\|P_Lu_i\|>(1+\delta)\sqrt s}\|P_Lu_i\|^2
                 \le C_{L,\delta}T/\sqrt{p+1}.
\]
Indeed, choose $1/(1+\delta)<c<1$ and cover the unit sphere in the
range of $P_L$ by $O_{L,c}(1)$ caps of the form $\langle v,e\rangle\ge c$.
Assign each index in the sum to a cap containing $P_Lu_i/\|P_Lu_i\|$.
For the indices $I$ in one cap, the midpoint bounds give
\[
 c\sum_{i\in I}\|P_Lu_i\|\le\Big\|\sum_{i\in I}u_i\Big\|
 \le\sqrt{T+|I|^2s}\le\sqrt T+\frac1{1+\delta}\sum_{i\in I}\|P_Lu_i\|.
\]
Thus the sum of the norms in each cap is $O_{c,\delta}(\sqrt T)$.
Multiplying by $\max_i\|u_i\|\le\sqrt{T/(p+1)}$ and summing over
the caps proves the claim.
Replacing the indicated columns of $P_L U$ by zero and dividing the others by
$1+\delta$ gives a matrix $\sqrt s\,V$ with $\|v_i\|\le1$ and
\[
 \|U-\sqrt s\,V\|_{\op}
 \le\sqrt{T/L}+\delta\sqrt T+\big(C_{L,\delta}T/\sqrt{p+1}\big)^{1/2}.
\]
Both $U$ and $\sqrt s\,V$ have Frobenius norm at most $\sqrt T$.
Expanding the difference of the Gram matrices gives
$\|U^\top U-sV^\top V\|_F\le2\sqrt T\,\|U-\sqrt s\,V\|_{\op}$.

For $i\ne j$, the projected endpoints with signs $\epsilon,\tau\in\{-1,1\}$
therefore satisfy
\begin{equation}\label{ends}
 \epsilon A_{ji}+\tau A_{ij}-\epsilon\tau D_{ij}\le sh_{ij}+R_{ij}.
\end{equation}
Here $R$ can be taken to be the sum of the absolute errors from the
four projection blocks and the Gram approximation. For $i=j$,
orthogonality before projection gives
\[
 2|A_{ii}|\le\|Pu_i\|^2+\|Pw_i\|^2
 \le D_{ii}=\|u_i\|^2+\|Pw_i\|^2 .
\]
The projection estimate for the two endpoints of this pair gives
$\|Pu_i\|^2-\|Pw_i\|^2\ge-R_{ii}$. Thus $D_{ii}\le2\|u_i\|^2+R_{ii}$.
On the diagonal the left side of \eqref{ends} is at most
$2|A_{ii}|+D_{ii}\le2D_{ii}$, so we add $2D_{ii}$ to each $R_{ii}$.
Since $\sum_i\|u_i\|^4\le T^2/(p+1)$, the new Frobenius norm is at
most three times the old one plus $4T/\sqrt{p+1}$. We obtain both
required norm bounds by first choosing $L$ large and $\delta$ small, then $p$
large, and finally $d$ large for fixed $p$. Averaging \eqref{ends}
with $\epsilon\tau$ or $\tau$ fixed gives the first bound in
\eqref{fourmore}. The two choices with $\epsilon\tau=-\sigma$
give the second.

Let $X$ project orthogonally onto $\ker W$. Since $D$ acts as the
identity there, $r=\dim\ker W=\tr X=\tr(DX)$. The matrix $(X_{ij}^2)$ is
positive semidefinite since it is a Gram matrix of tensor squares.
Its Frobenius inner product with $V^\top V$ is therefore nonnegative.
The same holds for $J$. Thus
\[
 \sum_{i,j}h_{ij}\le m^2,\qquad
 \sum_{i,j}X_{ij}^2h_{ij}\le\|X\|_F^2=r .
\]
Now \eqref{fourmore} and Cauchy--Schwarz with weights $h_{ij}\ge0$ give
\[
 r=\tr(DX)\le s\sum_{i,j}|X_{ij}|h_{ij}+\eta\|X\|_F
 \le(ms+\eta)\sqrt r ,
\]
which proves \eqref{rank}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{excess}]
Let $s=\rho(d,2d+k)$. We may assume $\liminf ds$ is finite and
choose optimal codes along a sequence realizing this lower limit.
Since $b\equiv k\pmod2$, \eqref{rank} yields
\[
 \lceil k/2\rceil=(k-b)/2+\lceil b/2\rceil\le(ms+\eta)^2 .
\]
For fixed $p$, the relation $m=d+O_p(1)$ gives $ms=ds+o(1)$.
Letting $d\to\infty$ and then $\eta\downarrow0$ proves the bound.
The simplex and its negative from the introduction, with one point
deleted when $k=1$, give $\rho(d,2d+k)\le1/d$ for $k=1,2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{asymptotic}]
Since $\lceil k/2\rceil\ge k/2$, the preceding lower bound gives
the first inequality for each fixed $k$ and sufficiently large $d$. Let
$h=\lceil k/2\rceil$. For every $\epsilon>0$ and all
sufficiently large fixed $h$, Bukh and Cox~\cite[Theorem~6]{bc} give
$d+h$ unit vectors in $\R^d$ whose pairwise inner products have
absolute value at most
$(1+\epsilon+o(1))\sqrt h/d$ as $d\to\infty$. Taking both signs
and deleting one point if $k$ is odd gives $2d+k$ points.
For $0<\epsilon<\eta$, the inequality $(1+\epsilon)\sqrt{2h/k}<1+\eta$
holds for all large $k$. The result follows by taking $d$ large for each such $k$.
\end{proof}

\section{Optimal codes with \texorpdfstring{$2d+1$}{2d+1} points}\label{exactsection}
For $k=1$, the rank estimate leaves one or three points outside the
nearly antipodal pairs. Three such points would force
$s\ge1/d-O(d^{-2})$, contradicting the second term of \eqref{expansion}.
With one point left, we compare two Gram matrices to prove uniqueness.

\begin{proof}[Proof of Theorem~\ref{main}]
Let $s$ be the solution of \eqref{target}. If the theorem fails for
infinitely many $d$, then in each such dimension there is a code of
$2d+1$ points with maximum inner product at most $s$ that is not
congruent to the proposed code. Since $ds\to1$, Lemma~\ref{loss}
applies. We first show that on a subsequence the code consists of
one point $y$ and $d$ pairs $a_i,b_i$ satisfying
\begin{equation}\label{near}
 \sum_i\|a_i+b_i\|^2=O(1),\qquad \max_i\|a_i+b_i\|=o(1).
\end{equation}

Fix $\eta>0$ with $(1+\eta)^2<2$ and then a sufficiently large
$p\ge2$. Since $b$ is odd and $ms\to1$, \eqref{rank} forces
$\ell=(b+1)/2$. To interpret the identity $2\ell-b=1$, join two exceptional points
if their limiting inner product is negative. The limiting Gram
matrix is block diagonal with one block for each component.
Each block $G$ of size $j$ contributes $2\operatorname{rank}G-j$
to $2\ell-b$. A singleton contributes one. For $j\ge2$, the matrix
$I-G$ is nonnegative and irreducible. Its largest eigenvalue is at
most one and is simple by Perron--Frobenius. Thus
$\operatorname{rank}G\ge j-1$ and the contribution is at least $j-2$.

Only an antipodal pair contributes zero. As the contributions sum
to one, the only other block is a singleton or a singular triple.
In the latter case the Perron eigenvector is a positive null vector
of the block.

By Lemma~\ref{match}, any two points that become antipodal are already
paired. Hence the singleton or triple contains all unpaired points and
both endpoints of any exceptional pair whose midpoint norm stays
positive in the limit. It contains at most one such pair, so the
second largest midpoint norm tends to zero. With $\sum_i\|u_i\|^2\le T$,
this gives \eqref{near} for the $d$ or $d-1$ pairs outside that block.

Suppose the block is a triple $y_1,y_2,y_3$. Normalize its positive null vector
$\lambda$ so that $\sum_i\lambda_i=1$. Then $\|\sum_i\lambda_i y_i\|=o(1)$.
Any convex combination $u$ of the other points satisfies $y_j^\top u\le s$.
Since $|\sum_j\lambda_j y_j^\top u|\le o(1)\|u\|$, isolating one term gives
\[
 -(1-\lambda_i)s-o(1)\|u\|\le\lambda_i y_i^\top u\le\lambda_i s.
\]
The limiting Gram matrix of $y_1,y_2$ is positive definite,
since the kernel for the triple is spanned by $\lambda>0$. Hence $\|w\|\le C\max_{i=1,2}|y_i^\top w|$ on
$E=\operatorname{span}\{y_1,y_2\}$ with $C$ independent of $d$.

The $m=d-1$ differences $a_i-b_i$ project into the $(d-2)$-dimensional
space $E^\perp$. In a dependence among the projections, we reverse
pairs to make the coefficients $q_i$ nonnegative and scale them to
sum to one. Thus
\[
 x=\sum_iq_i a_i,\qquad z=\sum_iq_i b_i,\qquad x-z\in E.
\]
As the $\lambda_i$ are fixed and positive, the bounds on
$y_i^\top x$ and $y_i^\top z$ give
$\|x-z\|\le O(s)+o(1)(\|x\|+\|z\|)$. Squaring and subtracting yields
\[
 2x^\top z=\|x\|^2+\|z\|^2-\|x-z\|^2
 \ge (1-o(1))(\|x\|^2+\|z\|^2)-O(s^2).
\]

For the reverse bound, let $c_i=s-a_i^\top b_i=1+s-\|a_i+b_i\|^2/2$.
By \eqref{near}, $c_i\ge1/2$ for large $d$ and $\sum_i|c_i-1|=O(1)$.
Hence $\sum_i c_i^{-1}=m+O(1)=d+O(1)$. Separating the paired terms
and applying Cauchy--Schwarz to $\sum_i q_i=1$ gives
\[
 x^\top z\le s-\sum_i c_iq_i^2
 \le s-\Big(\sum_i c_i^{-1}\Big)^{-1}=s-1/d+O(d^{-2}).
\]
Thus $s\ge1/d-O(d^{-2})$, contrary to \eqref{expansion}.
This leaves just one point $y$.

Let $A,B$ have columns $a_i,b_i$, respectively. The same dependence
argument in $y^\perp$ gives an orientation of the $d$ pairs and
nonnegative weights $q_i$ of sum one with
\[
 x=Aq=\alpha y+v,\qquad z=Bq=\beta y+v,\qquad
 v\perp y,\qquad\alpha\ge\beta ,
\]
where reversing all pairs if needed ensures $\alpha\ge\beta$.
Let $A_*,B_*$ denote the corresponding matrices of the proposed code
and let $\one$ be the all-ones column vector. By \eqref{expansion},
\[
 G_*=B_*^\top B_*=(1-s)I+sJ,\qquad
 C_*=A_*^\top B_*=sJ-\Delta I.
\]
We measure the deviations from these two matrices by writing
\[
 B^\top B=G_*-F,\qquad A^\top B=C_*+\operatorname{diag}(\delta)-H,
 \qquad F_{ii}=H_{ii}=0 .
\]
The matrices $F,H$ are entrywise nonnegative and $F$ is symmetric.
For the pair sums $U=A+B$ and $U_*=A_*+B_*$, with subscripts
denoting columns, we obtain
\[
 2\delta_i=\|U_i\|^2-\|(U_*)_i\|^2,\qquad
 \sum_i|\delta_i|=O(1),\qquad\max_i|\delta_i|=o(1),
\]
where the estimates follow from \eqref{near} and
$\|(U_*)_i\|^2=2(1+s-\Delta)=O(1/d)$.

Let $V=\sum_i(q_i-1/d)^2$, so $\|q\|^2=1/d+V$.
We estimate $x^\top z=\|v\|^2+\alpha\beta$ in two ways.
If $\beta<0$, then $\alpha\le s$ gives $\alpha\beta\ge s\beta\ge-s\|z\|$.
Otherwise $\alpha\ge\beta\ge0$. Since
$\|z\|^2=t^2+(1-s)V-q^\top Fq$, the tangent bound for the square
root at $t^2$ gives
\[
 x^\top z\ge\|v\|^2-s\sqrt{t^2+(1-s)V-q^\top Fq}
 \ge\|v\|^2-st-\frac{s}{2t}\big((1-s)V-q^\top Fq\big).
\]
On the other hand, $\Delta/d=s(1+t)$ gives
\[
 x^\top z=q^\top A^\top Bq=-st-\Delta V+\sum_i q_i^2\delta_i-q^\top Hq .
\]
The constant terms cancel, leaving
\begin{equation}\label{budget}
 \left(\Delta-\frac{s(1-s)}{2t}\right)V+\|v\|^2+
 q^\top Hq+\frac{s}{2t}q^\top Fq
              \le\sum_i q_i^2\delta_i.
\end{equation}

The $\delta_i$ may have either sign. Our aim is to bound their
total absolute value $L=\sum_i|\delta_i|$ by $o(1)L$. We first show
that the off-diagonal errors satisfy $\|F+H+H^\top\|_F^2\le o(1)L$.

Let $N=F+H+H^\top$ and $Q=dq$. After multiplication by $d^2$,
the right side of \eqref{budget} is at most
$2L+2\max_i|\delta_i|\|Q-\one\|^2$ since $Q_i^2\le2+2(Q_i-1)^2$.
The second term can be absorbed because $d^2V=\|Q-\one\|^2$,
the coefficient of $V$ tends to one and $\max_i|\delta_i|=o(1)$.
As $s/(2t)\asymp d^{-1/2}$ and $F,H,Q$ are entrywise nonnegative,
\[
 \|Q-\one\|^2+d^{-1/2}Q^\top NQ=O(L).
\]
For $i\ne j$, expanding $U_i^\top U_j$ and using $a_i^\top a_j\le s$
gives $N_{ij}\le4s-U_i^\top U_j$. Let $f=N\one$ and
$\gamma=\max_i\|U_i\|^2=o(1)$. Then
$\|f\|_\infty\le4ds+\sqrt{d\gamma}\|U\|_F=o(\sqrt d)$.
Some $Q_i$ may vanish. To remove the weights, we multiply
$2Q_iQ_j+(Q_i-1)^2+(Q_j-1)^2=1+(Q_i+Q_j-1)^2\ge1$
by $N_{ij}$ and sum to obtain
\[
 \Sigma N:=\sum_{i,j}N_{ij}
 \le2Q^\top NQ+2\|f\|_\infty\|Q-\one\|^2=O(\sqrt d\,L).
\]
Thus $\|f\|\le\sqrt{\|f\|_\infty\Sigma N}\le o(1)\sqrt{dL}$.

By Perron--Frobenius, $N$ has a nonnegative unit eigenvector $w$
for $\lambda=\|N\|_{\op}$. Since $N\le4sJ-U^\top U+\gamma I$
entrywise, testing against $w$ gives
\[
 \lambda\le4s(\one^\top w)^2-\|Uw\|^2+\gamma\le4sd+\gamma=O(1).
\]
Multiplying by $\lambda^2$ and using $\lambda\one^\top w=f^\top w$
gives $\lambda^3\le4s\|f\|^2+\gamma\lambda^2=o(1)$ since $L=O(1)$.

Let $u_i=\|U_i\|$ and $e_i=\sqrt{2|\delta_i|}$. Then
$u\le(C/\sqrt d)\one+e$ by the diagonal identity. Multiplying
$N_{ij}\le4s+u_i u_j$ by $N_{ij}$ and summing gives
\[
 \|N\|_F^2\le4s\Sigma N+u^\top Nu
 \le O(\Sigma N/d)+\frac{2C}{\sqrt d}f^\top e+\lambda\|e\|^2 .
\]
Since $\|e\|^2=2L$, the cross term is at most
$O(\|f\|\sqrt{L/d})\le o(1)L$. Thus $\|N\|_F^2\le o(1)L$.
Since $\|F\|_{\op}=o(1)$ and $\lambda_{\min}(G_*)=1-s$,
$B^\top B=G_*-F$ has eigenvalues bounded away from zero.
Thus $\|B^{-1}\|_{\op}=O(1)$.

To recover the diagonal errors, observe that $a_i^*$ and $b_i^*$
have the same projection onto the hyperplane spanned by the $b_j^*$
with $j\ne i$. Both have inner product $s$ with each spanning vector.
Since they are distinct unit vectors, this projection is their midpoint.
The sum of the spanning vectors has inner product $1+(d-2)s$ with
each of them. Hence
\[
 U_*=B_*R,\qquad R=c(J-I),\qquad c=\frac{2s}{1+(d-2)s}=O(1/d).
\]
Let $Z=U-BR$. Since $G_*R=B_*^\top U_*=G_*+C_*^\top$,
$B^\top Z=\operatorname{diag}(\delta)-H^\top-F+FR$.
Using $\|R\|_{\op}=O(1)$ and $\|\delta\|^2\le\max_i|\delta_i|L$ gives
\[
 \|Z\|_F^2\le C(\|\delta\|^2+\|N\|_F^2)\le o(1)L.
\]
For the $i$th column $R_i$ of $R$, expanding $\|BR_i+Z_i\|^2$ gives
$2\delta_i=\|Z_i\|^2+2R_i^\top B^\top Z_i-R_i^\top F R_i$.
Since $R_{ii}=0$, the cross term does not involve $\delta_i$.
Substituting for $B^\top Z$ gives
\[
 2\delta_i=\|Z_i\|^2-2c\sum_{j\ne i}(F_{ij}+H_{ij})
                  +c^2\sum_{j\ne i}\sum_{l\ne i} F_{jl}.
\]
Since $c=O(1/d)$ and $\Sigma N=O(\sqrt d\,L)$, summing absolute values gives
\[
 2L\le\|Z\|_F^2+(2c+dc^2)\Sigma N\le\varepsilon_d L,\qquad
 \varepsilon_d\to0.
\]
For all large $d$ we have $\varepsilon_d<2$, so $L=0$.
Thus $\|N\|_F^2\le o(1)L$ forces $F=H=0$.

Since $B^\top B=B_*^\top B_*$, the map $O=B_*B^{-1}$ is orthogonal.
Also $B_*^\top OA=B^\top A=C_*^\top=B_*^\top A_*$, so $OA=A_*$.
Now \eqref{budget} forces $V=0$ and $v=0$, so $x,z$ are the ordinary
means of the two simplices and are parallel to $y$. If $y_*$ is the proposed pole, then
$Ox=s y_*$ and $Oz=-t y_*$.
Thus $(\alpha-\beta)Oy=(s+t)y_*$. Since $\alpha\ge\beta$, we obtain
$Oy=y_*$, a contradiction.
\end{proof}

\section{Equality in the rank bound}\label{strictsection}
We return to the notation of Section~\ref{ranksection}. The rank
bound used only the estimate for $D$. Near equality also constrains
$A=U^\top W$ through \eqref{fourmore}. We show that for nullity at
least two these constraints force $\|U\|_{\op}=o(1)$. This removes
the weights in the equality conditions and leads to a contradiction
with a fourth moment bound.

\begin{proof}[Proof of strictness in Theorem~\ref{excess}]
Fix $k\ge3$ and let $r=\lceil k/2\rceil$. Suppose there is a sequence
of optimal codes with $s=\rho(d,2d+k)$ and $ds\to\sqrt r$.
As $\eta\downarrow0$, we choose $p\to\infty$ in Lemma~\ref{loss}
and then $d$ sufficiently large on the subsequence for each $p$.
Since $b$ is fixed for each $p$, we may require $b/d\le\eta$. Thus
$ms\to\sqrt r$ and \eqref{rank} gives
\[
 r\le m-d+\ell\le\dim\ker W\le(ms+\eta)^2=r+o(1).
\]
Both intermediate integers eventually equal $r$. In particular, $W$
has full row rank $m-r$. Let $B=V^\top V$, so $h_{ij}=1-B_{ij}$.
Lemma~\ref{loss} gives $\|U-\sqrt s\,V\|_{\op}=o(1)$ and $\|R\|_F=o(1)$.
By \eqref{fourmore}, the Frobenius norms of $A,D$ are at most
$2ms+\eta$, so $\|W\|_{\op}=O(1)$.

Let $X$ project orthogonally onto $\ker W$. In a matrix whose columns
form an orthonormal basis of $\ker W$, write row $i$ as $z_i^\top/\sqrt m$.
Then $X_{ij}=q_{ij}/m$ with $q_{ij}=z_i^\top z_j$. All averages are over independent
uniform indices $i,j$. Thus $\mathbb E zz^\top=I_r$ and
$\mathbb E\|z\|^2=r$. As in the proof of Lemma~\ref{loss},
\[
 \mathbb E h=1-\|\mathbb E v\|^2\le1,\qquad
 \mathbb E hq^2=\sum_{i,j}h_{ij}X_{ij}^2\le r.
\]
By $DX=X$ and \eqref{fourmore},
\[
 r=\langle D,X\rangle_F\le ms\,\mathbb E h|q|+o(1)
 \le ms\sqrt{(\mathbb E h)(\mathbb E hq^2)}+o(1).
\]
Since $ms\to\sqrt r$, this forces $\mathbb E h\to1$, $\mathbb E hq^2\to r$
and $\mathbb E h|q|\to\sqrt r$. Hence
\begin{equation}\label{tightmore}
 \mathbb E v=o(1),\qquad \mathbb E h(|q|-\sqrt r)^2=o(1),\qquad
 \mathbb E h|q^2-r|=o(1).
\end{equation}
The last estimate follows from the second by Cauchy--Schwarz,
since $\mathbb E h(|q|+\sqrt r)^2=O(1)$.

The trace controls the slack for $D_{ij}$ with weight $|X_{ij}|$.
To bound $A$ we remove this weight. Let $\sigma_{ij}$ be the sign of
$q_{ij}$, with sign one at zero. Write $\circ$ and $|X|$ for entrywise
multiplication and absolute value. By \eqref{fourmore}, $N=sh-\sigma\circ D+R$
satisfies $0\le N\le2(sh+R)$ entrywise and
\[
 \langle N,|X|\rangle_F=ms\,\mathbb E h|q|-r+O(\|R\|_F\sqrt r)=o(1).
\]
The entrywise upper bound gives $\|N\|_F=O(1)$.
Since $0\le h_{ij}\le2$, \eqref{tightmore} gives
$\|sh-|X|\circ h\|_F^2\le2\mathbb E h(ms-|q|)^2=o(1)$. Hence
\[
 \|N\|_F^2\le2\langle N,sh+R\rangle_F
 =2\langle N,|X|\circ h\rangle_F+o(1)
 \le4\langle N,|X|\rangle_F+o(1)=o(1).
\]
As $|A_{ij}-\sigma_{ij}A_{ji}|\le N_{ij}$ by \eqref{fourmore}, we obtain
\[
 D=X\circ h+o_F(1),\qquad A=\sigma\circ A^\top+o_F(1).
\]
The first identity gives $W^\top W=I-X+X\circ B+o_F(1)$.
Since $X\circ B$ is a Gram matrix of tensor products, it is positive
semidefinite. Thus $W^\top W$ is bounded below by $1-o(1)$ on
$(\ker W)^\perp$. As $W$ has full row rank, it follows that
\begin{equation}\label{fullmore}
 WW^\top\succeq (1-o(1))I_{m-r}.
\end{equation}

In the relation for $A$, we want to replace $\sigma_{ij}$ by
$q_{ij}/\sqrt r$. To keep large inner products from amplifying $R_{ij}$,
we first normalize the $z_i$. Their lengths are close to $\sqrt r$ on
average. Indeed, $X_{ij}=q_{ij}/m$ and the diagonal of $DX=X$ give
\[
 \mathbb E_i\big|\|z_i\|^2-\mathbb E_j h_{ij}q_{ij}^2\big|
 =\sum_i\Big|\sum_j(D_{ij}-h_{ij}X_{ij})X_{ij}\Big|
 \le\|D-X\circ h\|_F\|X\|_F=o(1).
\]
By \eqref{tightmore}, we can replace $q_{ij}^2$ by $r$ here with a further
error of $o(1)$. Since $\mathbb E_j h_{ij}=1-v_i^\top\mathbb E v=1+o(1)$
uniformly in $i$, we obtain $\mathbb E\big|\|z\|^2-r\big|=o(1)$.

Let $z_i^0,q_{ij}^0$ denote the original vectors and inner products.
We rescale each vector to length $\sqrt r$, choosing any direction at
zero, and write $z_i,q_{ij}$ for the new vectors and inner products.
Then $\mathbb E\|z-z^0\|^2\le\mathbb E\big|\|z^0\|^2-r\big|=o(1)$.
Expanding $q_{ij}-q_{ij}^0=(z_i-z_i^0)^\top z_j+(z_i^0)^\top(z_j-z_j^0)$
and using independence gives
\[
 \mathbb E(q-q^0)^2\le4r\,\mathbb E\|z-z^0\|^2=o(1).
\]
Also $\mathbb E zz^\top=I_r+o_F(1)$ by Cauchy--Schwarz.
For the original signs $\sigma_{ij}$, \eqref{tightmore} and $h\le2$ give
\[
 \mathbb E h(q-\sqrt r\,\sigma)^2
 \le 4\mathbb E(q-q^0)^2+2\mathbb E h(|q^0|-\sqrt r)^2=o(1).
\]
Thus $\mathbb E h|q^2-r|=o(1)$ still holds. Now $|q|\le r$, so
$|A_{ji}|\le sh_{ij}+R_{ij}$ gives
\[
 \|(\sigma-q/\sqrt r)\circ A^\top\|_F^2
 \le \frac{4(ms)^2}{r}\mathbb E h(q-\sqrt r\,\sigma)^2
      +O_r(\|R\|_F^2)=o(1).
\]
With $D_a=\operatorname{diag}((z_i)_a)$, the identity
$q_{ij}=\sum_a(z_i)_a(z_j)_a$ now gives
\begin{equation}\label{symmore}
 A=\frac1{\sqrt r}\sum_{a=1}^r D_a A^\top D_a+o_F(1).
\end{equation}

When we multiply \eqref{symmore} by its transpose, we need to control
$A^\top D_aD_b A$ for all $a,b$.
Let $C_i=z_i z_i^\top-I_r$, so $\langle C_i,C_j\rangle_F=q_{ij}^2-r$.
Since $0\le1-B_{ij}^2\le2h_{ij}$ and $\mathbb E h|q^2-r|=o(1)$,
\[
 \mathbb E B_{ij}^2(q_{ij}^2-r)
 =\mathbb E(q_{ij}^2-r)+o(1)=\|\mathbb E C\|_F^2+o(1)=o(1).
\]
To express this average as a sum of squares, note that
$V(D_aD_b-\delta_{ab}I)V^\top=\sum_i(C_i)_{ab}v_iv_i^\top$,
where $\delta_{ab}$ is the Kronecker delta. Expanding the squares
and using $\langle v_iv_i^\top,v_jv_j^\top\rangle_F=B_{ij}^2$ gives
\[
 \sum_{a,b}\|sV(D_aD_b-\delta_{ab}I)V^\top\|_F^2
 =(ms)^2\mathbb E B_{ij}^2(q_{ij}^2-r)=o(1).
\]
Each square tends to zero. Since $\|D_a\|_{\op}\le\sqrt r$ and
$U,\sqrt s\,V$ have bounded Frobenius norms, replacing each factor
$\sqrt s\,V$ in turn by $U$ costs $O_r(\|U-\sqrt s\,V\|_{\op})=o(1)$
in Frobenius norm. As $A=U^\top W$ and $\|W\|_{\op}=O(1)$,
multiplication on the left by $W^\top$ and on the right by $W$ gives
\begin{equation}\label{condmore}
 A^\top D_aD_b A=\delta_{ab}A^\top A+o_F(1).
\end{equation}

Let $\Phi(T)=r^{-1}\sum_a D_aTD_a$, so $\Phi(T)_{ij}=q_{ij}T_{ij}/r$.
Since $r$ is fixed and $\|A\|_F,\|D_a\|_{\op}$ are bounded, the errors
remain $o_F(1)$ when we multiply \eqref{symmore} by its transpose.
By \eqref{condmore},
\[
 AA^\top=\frac1r\sum_{a,b}D_a(A^\top D_aD_b A)D_b+o_F(1)=\Phi(A^\top A)+o_F(1).
\]
By cyclicity of the trace,
$\langle D_aAA^\top D_a,D_bAA^\top D_b\rangle_F=\|A^\top D_aD_b A\|_F^2$.
By \eqref{condmore}, only the $r$ terms with $a=b$ contribute to the leading term. Hence
\[
 \|\Phi(AA^\top)\|_F^2=\frac1{r^2}\sum_{a,b}\|A^\top D_aD_b A\|_F^2
 =\frac1r\|A^\top A\|_F^2+o(1).
\]
Since $\Phi$ is self-adjoint for the Frobenius inner product and
$\|AA^\top\|_F=\|A^\top A\|_F$, Cauchy--Schwarz yields
\[
 \|AA^\top\|_F^2=\langle\Phi(AA^\top),A^\top A\rangle_F+o(1)
 \le \frac1{\sqrt r}\|AA^\top\|_F^2+o(1).
\]
Since $r\ge2$, the factor $1/\sqrt r$ is strictly less than one.
Hence $\|AA^\top\|_F=o(1)$. By \eqref{fullmore},
$AA^\top=U^\top WW^\top U\succeq(1-o(1))U^\top U$,
so $\|U\|_{\op}=o(1)$ and $\sqrt s\,\|V\|_{\op}=o(1)$.
Since $ms\to\sqrt r$ and $\|V\|_F^2\le m$, it follows that
\[
 \mathbb E B_{ij}^2=m^{-2}\|V^\top V\|_F^2
 \le m^{-2}\|V\|_{\op}^2\|V\|_F^2=o(1).
\]
We can now remove the weight $h$. Indeed, $h_{ij}=1-B_{ij}$ and
$|q|\le r$ imply
$\mathbb E|q^2-r|\le\mathbb E h|q^2-r|+O_r(\mathbb E|B_{ij}|)=o(1)$,
and boundedness gives $\mathbb E[(q^2-r)^2]=o(1)$.
On the other hand, if $c_i\in\R^{r^2}$ lists the entries of $C_i$,
Cauchy--Schwarz applied to the eigenvalues of $\mathbb E cc^\top$ gives
\[
 \mathbb E[(q_{ij}^2-r)^2]=\|\mathbb E cc^\top\|_F^2
 \ge\frac{(\mathbb E\|c\|^2)^2}{r^2}=(r-1)^2,
\]
where $\|C_i\|_F^2=r(r-1)$. As $r\ge2$, this positive lower bound
contradicts the preceding estimate. Thus no such sequence of
codes exists, proving strictness.
\end{proof}

\section*{Use of AI}
OpenAI's ChatGPT assisted in developing and checking the mathematical
arguments and in preparing the manuscript. The author is responsible
for the content of the paper.

\end{document}